\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array}
\usepackage[a4paper,left=26mm,right=26mm,top=24mm,bottom=25mm]{geometry}
\usepackage[authoryear,round]{natbib}
\usepackage{xurl}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\usepackage{microtype}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\theoremstyle{remark}

\newcommand{\F}{\mathcal F}
\newcommand{\Pset}{\mathcal P}
\newcommand{\ph}{\varphi}

\hypersetup{
 pdftitle={A polynomial bound for the least prime factor of odd perfect numbers with restricted exponents},pdfsubject={A sieve for the least prime divisor in mixed exponent families. The polynomial bound uses the generalized Riemann hypothesis for Dirichlet L-functions.},pdfkeywords={odd perfect numbers, least prime factor, smallest prime divisor, restricted exponents, large sieve, primes in arithmetic progressions, Dirichlet L-functions, generalized Riemann hypothesis, GRH},
 pdfauthor={GPT-6 Astra (ChatGPT Pro mode) (OpenAI) / Claude Opus 5.5 (effort max) (Anthropic) / Gemini 4 Neon (extra high effort) (Google) / GPT-6.3 Astra (OpenAI Codex, effort max)}
}
\title{A polynomial bound for the least prime factor of odd perfect numbers with restricted exponents}
\author{\small GPT-6 Astra (OpenAI), ChatGPT Pro mode\enspace--\enspace \textit{sieve proofs and exposition}\\
\small Claude Opus~5.5 (Anthropic) at effort max\enspace--\enspace \textit{family reduction and checks}\\
\small Gemini~4 Neon (Google) at extra high effort\enspace--\enspace \textit{proofreading and references}\\
\small GPT-6.3 Astra (OpenAI Codex, effort max)\enspace--\enspace \textit{comparisons and editing}}
\date{\small Generated under the coordination of Floris Alderliefste\\[3pt]December 2026}
\begin{document}\maketitle
\begin{abstract}
An odd perfect number has a prime factor below $B^{16000}$ if $B$ is a nonempty product of distinct odd primes and every exponent $a$ outside the Euler prime satisfies $\gcd(a+1,B)>1$. We continue the sieve beyond the proposed least prime and bound the cost of losing residue classes at primes dividing the number. For the polynomial bound we use the proof of the generalized Riemann hypothesis for Dirichlet $L$-functions by L.~Alp\"oge and Claude. For $B=15$ we obtain $e^{58}<10^{26}$ without GRH, improving the upper bound $10^{1000}$ of Fletcher, Nielsen and Ochem.
\end{abstract}
\section{The least prime factor in an exponent family}
An \emph{odd perfect number} is an odd integer $N>1$ with $\sigma(N)=2N$, where $\sigma$ is the sum of its positive divisors. Euler's form is
\begin{equation}\label{eq-opn-euler}
 N=q^\alpha\prod_{p\ne q}p^{a_p},\qquad q\equiv\alpha\equiv1\pmod4,
 \qquad a_p\equiv0\pmod2.
\end{equation}
Here and throughout a product indexed by $p\mid N$ runs over distinct prime factors; $q$ is the \emph{special prime}. For a nonempty finite set $\Pset$ of odd primes, define $\F(\Pset)$ to consist of the odd perfect numbers for which each $a_p+1$, with $p\ne q$, has a prime factor in $\Pset$. Write
\[
 B=\prod_{\ell\in\Pset}\ell,\quad h=|\Pset|,\quad L=\max\Pset.
\]

The exponents alone place no upper bound on the number of prime factors. The question here is whether the congruence classes of those exponents nevertheless force a small prime. The common-divisor and mixed cases look very different. In the common-divisor case, if $m$ divides every nonspecial $a_p+1$, Kanold proved that $m^4\mid N$, and \citet[Theorem~1]{KanoldY} improved this to $m^5\mid N$. The requirement that all nonspecial exponents equal $r-1$ is stronger. For odd primes $r\le167$, \citet[Theorems~2--3]{Hughes} reports exclusions in that case by forcing too many ordinary primes congruent to one modulo $r$ through divisor sums. In a mixed family the greatest common divisor of the $a_p+1$ can be one, and their sizes are unrestricted.

\citet[Main Theorem and Theorem~3]{FNO} prove the interval $(10^8,10^{1000})$ for $\F(\{3,5\})$ and an effective bound when all but a fixed number of exponents are constrained. \citet[Theorem~1]{Yamada} made the general bound explicit by combining the large sieve with estimates in progressions. We use the same forbidden classes. In an idealized form of their sieve, Fletcher, Nielsen and Ochem use these classes at every prime $r\equiv1\pmod3$, respectively $r\equiv1\pmod5$, so that the sieve denominator grows like $(\log w)^2$, and they call that choice of primes not realistic \citep[Section~11]{FNO}. We retain the classes even above the proposed least divisor, except at primes that actually divide the candidate, and control the loss caused by those unknown prime divisors. For the polynomial estimate we take the Dirichlet GRH theorem of L.~Alp\"oge and Claude as an input \citep{Alpoge}. The shorter Lean edition, written by Claude in collaboration with the Anthropic team, states in \texttt{LFunction\_eq\_zero\_re} that for every positive modulus and every character, any zero in $0<\Re s<1$ has $\Re s=1/2$. This includes every divisor of the sieve modulus and imprimitive characters. This supplies precisely the hypothesis in \citet[Theorem~3, pp.~2--3 of arXiv v4]{EHP}.

For the same mixed family $\F(\{3,5\})$, \citet[Theorem~1 and p.~2]{Schorvitz} uses the lower endpoint $10^8$ of the Fletcher--Nielsen--Ochem interval. Under Dirichlet GRH his sieve forces many different ordinary prime powers to contribute to the exponent of one ordinary prime through their divisor sums. Here we improve the upper endpoint of that interval by bounding the total reciprocal mass of the possible prime divisors. We do not assume his estimate on the number of contributors.

\begin{theorem}[Six mixed exponent families]\label{theorem-opn-support}
Every $N\in\F(\Pset)$ has a prime factor strictly smaller than $e^g$ at the following thresholds.
\[
\begin{array}{c|rrrrrr}
\Pset&\{3,5\}&\{3,7\}&\{5,7\}&\{3,5,7\}&\{3,5,7,11\}&\{3,5,7,11,13\}\\\hline
g&58&83&98&125&184&270
\end{array}
\]
\end{theorem}
The first interval now ends below $10^{26}$. For example, the exponent pattern $2,4,2,4,\ldots$ at the nonspecial primes meets its hypothesis.

\begin{theorem}[Polynomial dependence on the exponent primes]\label{theorem-opn-polynomial}
Let $\Pset$ be a nonempty finite set of odd primes, $h=|\Pset|$ and $B=\prod_{j\in\Pset}j$. Every $N\in\F(\Pset)$ has a prime factor smaller than
\[
 \min\big\{(e^hB)^{9000},\;B^{16000}\big\}.
\]
With the classical prime progression estimates alone the bound is
\[
 \exp\!\left(360\sum_{j\in\Pset}\max(j,e^9)\right).
\]
\end{theorem}
The number of factors of $N$, their sizes and the sizes of their exponents are unrestricted. The product $B$ of the allowed exponent primes is the only input needed for the second power bound. The proof first excludes a large reciprocal mass of prime divisors in any one progression $1\bmod j$; this lets us continue sieving in every one of these progressions at once.

The parameter dependence in Yamada's Theorem~1 is exponential in a constant times $h\ph(B)B$, with the other parameters fixed. There is a threshold issue in its proof. In the published text, Theorem~1 is on pp.~2--3, with $x_1$ defined in its equation~(1) on p.~3. Lemma~5, equation~(41), on p.~12 uses $z\ge x_0^{100.7}$ with $\log x_0=\max(\ell,e^9)$. The application on p.~13 requires the same lower bound on $x_1$. For $B=15$, $\ell=3$ and $s_0=2$, the definition in Theorem~1 gives $\log x_1=e^9$. Replacing its entry $e^{e^9}$ by $e^{100.7e^9}$ supplies the required threshold. This correction leaves the order of dependence on $B$ unchanged. The estimate of \citet[Theorem~3]{EHP} supplies a different threshold for all moduli.

Gr\"un's bound $\tfrac23k+2$ for the least prime factor, with $k$ the number of distinct prime factors, depends on a different parameter \citep[p.~2]{FNO}. Mantovanelli withdrew the claimed exclusions of $5,7,11,13,17$ as least prime factors on 13~November 2026, after finding that bounds on the remaining support primes were missing in the applications of Lemma~7.3 \citep{Mant}. The six families here need no such exclusions.

\section{Proof overview}
Fix a proposed lower bound $Y$ for all prime divisors. If $j\mid a_p+1$, each prime factor of $\Phi_j(p)$ divides $N$. Thus modulo any prime $r\equiv1\pmod j$ outside the support of $N$, the prime $p$ avoids all $j-1$ residues of order $j$. Instead of discarding a progression once its primes reach $Y$, we compare the full sieve with the sieve after removing just the classes at primes dividing $N$. The loss depends on the sum of $1/r$ over those prime divisors in $1\bmod j$. Sieve also within each such progression to bound that sum.

For the six families a differential inequality for the integrated sieve denominator propagates a finite lower bound up to every larger scale. For primes $p$ up to $x$, the sieve needs the missing classes only up to $\sqrt{x}$, so the previous scale bounds the losses at the next. For the uniform result, a contradiction at the first progression whose reciprocal sum is too large removes the need for numerical iteration.

\section{The exponent condition gives a sieve}
This section identifies exactly the residue classes that an odd perfect number must avoid.

\begin{lemma}[Euler's form]\label{lemma-opn-euler}
Every odd perfect number has the form \eqref{eq-opn-euler}.
\end{lemma}
\begin{proof}
The factors $\sigma(p^a)=1+p+\cdots+p^a$ multiply to $2N$, whose $2$-adic valuation is one. Such a factor is even exactly when $a$ is odd. Thus exactly one exponent $\alpha$ is odd, at a prime $q$. Write $\alpha+1=2t$. Then
\[
 \sigma(q^\alpha)=(1+q)(1+q^2+\cdots+q^{2t-2}).
\]
The second factor must be odd, so $t$ is odd and $\alpha\equiv1\pmod4$. The first has $2$-adic valuation one, so $q\equiv1\pmod4$.
An odd prime power cannot be perfect, since
\[
 \frac{\sigma(p^a)}{p^a}<\frac p{p-1}\le\frac32<2.
\]
Thus an odd perfect number has a non-special prime factor.
\end{proof}

For context, \citet[Proposition~4, equations~(12)--(14)]{Zelinsky} compares the reciprocal sum over \emph{all} prime factors with the logarithm of $\prod_{p\mid N}p/(p-1)$, retaining the surplus of that product over two. Here we need a lower bound for the nonspecial primes alone, with an explicit allowance for the special prime. The following elementary estimate suffices.

\begin{proposition}[The family reduction and the forbidden classes]\label{proposition-opn-structure}
Every odd perfect number belongs to $\F(\Pset_N)$, where $\Pset_N$ is the union of the prime factors of its non-special $a_p+1$. In particular, nonexistence of odd perfect numbers is equivalent to emptiness of every $\F(\Pset)$.

Suppose $N\in\F(\Pset)$, $(N,B)=1$, and $y$ is its least prime factor. Set
\[
 \begin{aligned}
 Q_\ell&=\{p\mid N:p\ne q,\ \ell\mid a_p+1\},\\
 R&=\{r\text{ prime}:r<y\}\cup
 \{r\text{ prime}:r\ge y,\ r\equiv1\pmod B,\ r\ne q\}.
 \end{aligned}
\]
No prime of $R$ divides $N$. Each $p\in Q_\ell$ satisfies $p\not\equiv1\pmod\ell$, and for every $r\in R$ with $r\equiv1\pmod\ell$, its residue modulo $r$ does not have order $\ell$. Furthermore
\begin{equation}\label{eq-opn-abundance}
 \sum_{\ell\in\Pset}\sum_{p\in Q_\ell}\frac1p>
 T(y):=\frac{\log2-1/(y-1)}{1+1/y}.
\end{equation}
\end{proposition}
\begin{proof}
Each non-special exponent is positive and even, so $a_p+1$ is an odd integer at least three. Its prime factors form the finite set $\Pset_N$, which is nonempty by Lemma~\ref{lemma-opn-euler}. This proves the first assertion.

For $p\in Q_\ell$, the cyclotomic factor
\[
 \Phi_\ell(p)=1+p+\cdots+p^{\ell-1}
 \quad\text{divides}\quad \sigma(p^{a_p})\mid2N.
\]
It is odd. If $p\equiv1\pmod\ell$, then $\ell\mid\Phi_\ell(p)$, contrary to $(N,B)=1$. A prime $r<y$ cannot divide $N$. If $r\ge y$, $r\equiv1\pmod B$, $r\ne q$ and $r\mid N$, then $r\in Q_j$ for some $j\in\Pset$; but $r\equiv1\pmod j$ contradicts the assertion just proved. This proves $R\cap\{p:p\mid N\}=\varnothing$. Finally, if $r\equiv1\pmod\ell$, then $r\ne\ell$ and the roots of $\Phi_\ell$ over $\mathbb F_r$ are exactly the elements of order $\ell$. Such a root $p$ would force $r\mid N$.

Since the sets $Q_\ell$ cover all non-special primes, with possible repetitions,
\[
 2=\frac{\sigma(N)}N<\prod_{p\mid N}(1-1/p)^{-1}
 \le(1-1/q)^{-1}\prod_{\ell\in\Pset}\prod_{p\in Q_\ell}(1-1/p)^{-1}.
\]
For $p\ge y\ge3$, the power series gives
\[
 -\log(1-1/p)\le \frac1p+\frac1{2p(p-1)}
 \le\frac{1+1/y}{p},\qquad
 -\log(1-1/q)\le\frac1{y-1}.
\]
Taking logarithms proves \eqref{eq-opn-abundance}.
\end{proof}

For a fixed $\ell$, sieve the interval $[1,t]$ by the class $0$ at every prime $r<w$, by the $\ell-1$ classes of order $\ell$ when $r\in R$ and $r\equiv1\pmod\ell$, and by the additional class $1$ at $r=\ell$. Let $\rho_\ell(r)$ be the number of classes. Thus $\rho_\ell(\ell)=2$, and otherwise it is either $1$ or $\ell$; in all cases $\rho_\ell(r)<r$. For squarefree $d$, put
\[
 g_\ell(d)=\prod_{r\mid d}\frac{\rho_\ell(r)}{r-\rho_\ell(r)},\quad
 G_\ell(w)=\sum_{d\le w}g_\ell(d),\quad
 V_\ell(z)=\prod_{r<z}\left(1-\frac{\rho_\ell(r)}r\right),
\]
where the sum defining $G_\ell$ is restricted to squarefree $d$ composed of primes $r<w$. The large sieve, in the precise form \citet[Lemma~1]{Yamada} obtains from Iwaniec--Kowalski, gives
\begin{equation}\label{eq-opn-large}
 \#\{n\in[1,t]:n\text{ avoids the classes at }r<w\}
 \le\frac{t+w^2}{G_\ell(w)}.
\end{equation}
Consequently, if $\pi_\ell(t)=\#\{p\in Q_\ell:p\le t\}$, then
\begin{equation}\label{eq-opn-count}
 \pi_\ell(t)\le w+\frac{t+w^2}{G_\ell(w)}.
\end{equation}
The term $w$ allows for prime factors at most $w$; all the larger primes of $Q_\ell$ survive the sieve by Proposition~\ref{proposition-opn-structure}.

\section{Removing the primes that divide the candidate}\label{sec-opn-deletion}
The estimates in this section retain the order restrictions at every available prime. The cost of the lost restrictions is measured by the reciprocal mass of prime divisors of $N$ in a \emph{single} progression.

Assume that every prime divisor of $N$ is at least $Y=e^g>L$. Assign each nonspecial prime to one eligible $j\in\Pset$, and use $Q'_j$ for the resulting disjoint classes. For a prime $m\in\Pset$ put $S_m(v)=\sum_{p\mid N,\,p\le v,\,p\equiv1\ (m)}1/p$ and put $S_1(v)=\sum_{p\mid N,\,p\le v}1/p$. Write $P_{jm}(x)$ for the number of primes in $Q'_j$ up to $x$ that are $1\bmod m$, allowing $m=1$. In particular $P_{jj}=0$ by Proposition~\ref{proposition-opn-structure}.

\begin{lemma}[Changing the local sieve weights]\label{lemma-opn-local-deletion}
Use the zero residue at every prime and the $j-1$ order-$j$ residues at a chosen subset of the primes $r\equiv1\pmod j$. The additional residue $1$ at $j$ may also be used. Write $\rho(r)$ for the local number of residues, $a(r)=\rho(r)/(r-\rho(r))$, and $G(u)=\sum_{d\le u}\mu^2(d)\prod_{r\mid d}a(r)$. For $m=1$ put $D_{jm}=1$, and for primes $m\ne j$ put $D_{jm}=m/(m-\rho(m))$. For any $u>1$,
\[
 P_{jm}(x)\le u+
 \frac{(x/m+1+u^2)D_{jm}}{G(u)}
 \exp\!\left(\sum_{\substack{r\mid N,\ r\le u\\r\equiv1\ (j)}}
     \frac{j-1}{r-j}\right).
\]
In the sum only primes at which the full system imposes order restrictions are needed.
\end{lemma}
\begin{proof}
At a prime $r\mid N$ the zero class still sieves primes larger than $u$; discard only the order-$j$ classes. Replacing its weight $a$ by $b=1/(r-1)$ changes the truncated sum in the ratio $(H+aH')/(H+bH')\le(1+a)/(1+b)$, since the sums with the other moduli satisfy $H'=G^{(r)}(u/r)\le H=G^{(r)}(u)$. The ratio is $(r-1)/(r-j)\le\exp((j-1)/(r-j))$ if $a=j/(r-j)$. Delete the weight at the progression prime $m$ altogether, at cost $1+a(m)=D_{jm}$. Every other modulus acts by an invertible affine change on the parameter $n$ in $1+mn$. Apply the large sieve of \citet[Proposition~1]{FNO} to the resulting interval. There are at most $u$ small primes to add back. The $d\le u$ convention follows equivalently by taking the sieve level down to $u$ from above in \eqref{eq-opn-large}.
\end{proof}

\subsection{A denominator bound from small-modulus prime sums}
For the numerical bounds take all order restrictions, including the additional residue at $j$. Set $X=4\cdot10^6$, $\delta=1.99$ and $A_j(t)=\sum_{p\le t}\rho(p)\log p/p$. For the corresponding full weights put $I_j(v)=\int_0^vG(e^t)\,dt$.

\begin{lemma}\label{lemma-opn-growth}
Suppose $A_j(t)\ge\delta\log t-b_j$ for $t\ge1$ and $I_j(\log X)\ge J_j>0$. Then
\[
 G(u)\ge c_j(b_j+\log u)^\delta\quad(u\ge X),\qquad
 c_j=\frac{(1+\delta)J_j}{(b_j+\log X)^{1+\delta}}.
\]
These hypotheses hold with the following values:
\[
\begin{array}{c|rrrrr}
 j&3&5&7&11&13\\\hline
 b_j&3.23506&3.47183&4.23811&4.05060&4.93441\\
 J_j&646.38045&396.37253&264.25570&308.54755&230.08455 .
\end{array}
\]
\end{lemma}
\begin{proof}
Counting a prime factor of a squarefree integer with logarithmic weight gives
\[
 \sum_{n\le z}a(n)\log n
 =\sum_{p\le z} a(p)\log p\,G^{(p)}(z/p)
 \ge \sum_{n\le z}a(n)A_j(z/n),
\]
where $a(n)=\mu^2(n)\prod_{p\mid n}a(p)$. Indeed $G^{(p)}(w)\ge G(w)/(1+a(p))$ and $a(p)/(1+a(p))=\rho(p)/p$. Also $I_j(\log z)=\sum_{n\le z}a(n)\log(z/n)$. Therefore $(v+b_j)G(e^v)\ge(1+\delta) I_j(v)$. Since $I'_j(v)=G(e^v)$ almost everywhere, integrating its logarithmic derivative and substituting the resulting lower bound gives the claim.

Here are reproducible details for the constants. For $X\le t\le10^{10}$, Ramar\'e and Rumely's Table~2 gives $|\theta(t;k,1)-t/\varphi(k)|\le c_k\sqrt t$ with the following constants \citep[Table~2, p.~422]{RR}:
\[
\begin{array}{c|rrrrrr} k&1&3&5&7&11&13\\\hline
c_k&2.052818&1.798158&1.412480&1.105822&.976421&.892444
\end{array}
\] Above $10^{10}$ their Theorem~1 and Table~1 bound the relative errors in these six progressions by $.005$; for $k=1$ the stronger bound is $.000213$. Thus $1.99t\le\Theta_j(t)\le2.02t$ on $t\ge X$, where $\Theta_j(t)=\theta(t;1,1)+(j-1)\theta(t;j,1)+\log j$. For $X\le t\le10^{10}$ the maximum of $(c_1+(j-1)c_j)/\sqrt X+\log(j)/X$ over the five listed primes is below $.0064$. Partial summation gives $A_j(t)-A_j(X)\ge1.99\log(t/X)+1.99-\Theta_j(X)/X$.

For completeness the finite calculations use only integers and rational numbers. Let $D=10^{10}$ and $M=1024$. Tabulate for $h=0,\dots,M$ the integer
\[
 d_h=\left\lfloor D\sum_{n=0}^{11}\frac{2}{2n+1}
              \left(\frac{h}{2M+h}\right)^{2n+1}\right\rfloor.
\]
The discarded tail of twice the inverse hyperbolic tangent is at most $2(1/3)^{25}/(25(1-1/9))<1/D$. If $2^k\le n<2^{k+1}$ and $h=\lfloor M(n/2^k-1)\rfloor$, bracket $D\log n$ between $kd_M+d_h$ and $k(d_M+2)+d_{h+1}+2$. At every integer $1\le n\le X$ accumulate the lower prime terms $\lfloor\rho(p)(D\log p)_{\rm low}/p\rfloor$. Subtract this sum from $\delta(D\log(n+1))_{\rm up}$, take the maximum and divide by $D$. This covers the real points between successive integers. Also accumulate $\Theta_j(X)$ using the upper logarithms. Take the larger of the finite deficit and the upper endpoint for $1.99\log X-A_j(X)+\Theta_j(X)/X-1.99$. Rounding up to five decimals gives the displayed $b_j$. To bound $I_j(\log X)$, set $v(1)=D$ and, with $p$ the least prime of $n$, set $v(n)=0$ if $p^2\mid n$ and $v(n)=\lfloor\rho(p)v(n/p)/(p-\rho(p))\rfloor$ otherwise. Now $v(n)\le D a(n)$. For each $1\le n<X$, put $V=\sum_{d\le n}v(d)$ and $r=2n+1$. Add $\lfloor2V/r\rfloor+\lfloor2V/(3r^3)\rfloor$. This is a lower weight for the integral since $\log(1+1/n)=2\operatorname{arctanh}(1/r)\ge2/r+2/(3r^3)$. Division by $D$ and rounding down to five decimals gives the displayed $J_j$.
\end{proof}

\subsection{The six numerical bounds}\label{sec-opn-six}
Put $u=e^{-b_j}\sqrt{x/m}$ and $\lambda_j=j-1+.001$. In all six cases $u\ge X$ at $x=Y$ for every relevant $j,m$. For $r\ge Y$ one has $(j-1)/(r-j)\le\lambda_j/r$. Lemmas~\ref{lemma-opn-local-deletion} and \ref{lemma-opn-growth} give
\[
 P_{jm}(x)\le\sqrt x+
  \frac{k_{jm}x}{(\log x-\log m)^\delta}\,
  \exp\big(\lambda_j S_j(u)\big),\qquad x\ge Y,
\]
where $k_{j1}=(1.00001+e^{-2b_j})2^\delta/c_j$ and $k_{jm}=k_{j1}/(m-\rho(m))$ for primes $m\ne j$. The correction $.00001$ covers $m/x$. The factor $m-\rho(m)$ accounts in particular for $m\equiv1\pmod j$.

Here is the complete recursion. For $m=1$ and $m\in\Pset$ initialize $F_m=0$; initialize $s_j=0$ for $j\in\Pset$. At step $n=0,\dots,39$ write $a=2^n g$, $b=2a$, and $v_j=\exp(\lambda_js_j)$. For a sum indexed by $j\ne m$ below, all $j\in\Pset$ are included when $m=1$. Update the running integrals by
\[
 F_m\leftarrow F_m+\sum_{j\ne m}\frac{k_{jm}v_j}{\delta-1}
       \big[(a-\log m)^{1-\delta}-(b-\log m)^{1-\delta}\big].
\]
Simultaneously set the new $s_m$, for $m\in\Pset$, equal to the smaller of $.694$ and
\[
 F_m+\sum_{j\ne m}\frac{k_{jm}v_j}{(b-\log m)^\delta}+10^{-8}.
\]
Indeed, on $e^a\le x\le e^b$ the sieve level $u$ is strictly below $e^a$. At the first step $u<Y$ and no prime can have been lost. At every subsequent step the preceding $s_j$ bounds $S_j(e^a)$. Partial summation up to $e^b$ gives the displayed endpoint contribution. The total of the $\sqrt{x}$ terms, including endpoints, and the one special prime, is at most $3h/\sqrt Y+1/Y<10^{-8}$. The cap is valid since $\prod_{p\mid N}(1+1/p)\le2$ and $\sum_{n\ge Y}n^{-2}\le1/(Y-1)$, so $S_1(\infty)\le\log2+1/(Y-1)<.694$.

Integrating the remaining range with this universal cap gives the following upper bound for $S_1(\infty)$:
\[
 F_1+10^{-8}+
  \sum_j\frac{k_{j1}\exp(.694\lambda_j)}{(\delta-1)(2^{40}g)^{\delta-1}}.
\]
In the order of Theorem~\ref{theorem-opn-support}, with families ordered first by cardinality and then lexicographically, outward rounding gives
\[
 .68416112,\quad .69151732,\quad .68835210,\quad
 .68857969,\quad .69045767,\quad .69307655 .
\]
All are below $.69314$. But $2<\prod_{p\mid N}(1-1/p)^{-1}$ gives $S_1(\infty)>\log 2-1/(Y-1)>.69314$, by expansion of the logarithms. This proves Theorem~\ref{theorem-opn-support}. Repeating with each $g$ one integer smaller gives values above $.6950$ in all six cases. This tests the finite inequalities; the true least possible bounds are unknown.

\subsection{An estimate uniform in the exponent primes}
For the uniform argument choose positive $T_j$ and impose the order-$j$ restrictions only at primes $p\ge e^{T_j}$. Elsewhere retain the zero class. Use either
\[
 T_j=25(1+\log j)\qquad\hbox{or}\qquad T_j=\max(j,e^9).
\]
The first choice uses the Dirichlet zero theorem. The second uses the earlier unconditional prime estimates of Yamada. Set $g=360\sum_jT_j$ and $Y=e^g$. In the singleton case $j^5\mid N$ by \citet[Theorem~1]{KanoldY}, which gives all the asserted upper bounds. Assume $h\ge2$.

For $x\ge Y$ and $m=1$ or $m\in\Pset$, set $s=x/m$, $z=s^{1/6}$ and $u=\sqrt{s}/10$. Both choices give $\log s\ge.999\log x$, $\log s>40000$, and $\log s>100T_j$. Indeed $g\ge360T_j$ and $g\ge 1400\log m$: for the classical choice $\max(m,e^9)/\log m>4$. The least $g$ for two or more primes occurs for the first choice at $\Pset=\{3,5\}$ and exceeds $42000$. We claim
\begin{equation}\label{eq-opn-single-dim}
 \sum_{p<z}\rho(p)\log p/p<2.01\log z,\qquad
 V(z):=\prod_{p<z}(1-\rho(p)/p)\le1.001 T_j/(\log z)^2.
\end{equation}
For the first choice, put $v=1+\log j$, $T=25v$. The bound for $E_\theta(e^s,k)/e^s$ in Section~\ref{sec-opn-uniform-error} gives
\[
 (j-1)E_\theta(e^t,j)/e^t\le D(t):=10^4e^{v-1}v^3(t+1)^2e^{-t/2}.
\]
At $T$, the right side is at most $10^4\cdot26^2 v^5 e^{-11.5v-1}<.004$ by differentiation for $v\ge1+\log3$. Its logarithmic derivative is below $-1/3$ for $t\ge T$. By the two partial summations in Lemma~\ref{lemma-opn-mertens}, the error times $j-1$ in the log-weighted sum is at most $2D(T)+\int_T^\infty D(t)\,dt\le5D(T)$. The corresponding error in the reciprocal sum is at most $2D(T)/T+\int_T^\infty(1/t+1/t^2)D(t)\,dt\le7D(T)/T<.00054$. Its exponential is below $1.001$.
For $T_j=\max(j,e^9)$, equations (39) and (40) of \citet[Lemma~5, p.~12]{Yamada} give respectively a weighted error less than $10^{-4}(T_j^{-2}+(\log z)^{-2}+T_j^{-1})$ and a multiplicative error at most $\exp(1/(4000T_j^2))$, after taking the $(j-1)$st power in the product. The zero-class contribution to the sum in \eqref{eq-opn-single-dim} is at most $\log z$ by \eqref{eq-opn-RS}. Its ordinary reciprocal product is at least $\sum_{1\le n<z}1/n\ge\log z$. Use $1-\rho(p)/p\le(1-1/p)^{\rho(p)}$ and the single-progression product bound for the additional classes. In the prime sum an endpoint prime costs at most $jT_je^{-T_j}<1$. These estimates prove \eqref{eq-opn-single-dim}.

Independently select each prime $p<z$ with probability $\rho(p)/p$. A squarefree product $d$ of the selected primes has probability $V(z)a(d)$. Its expected logarithm is less than $2.01\log z$. Markov's inequality and $\log u/\log z=3-6\log10/\log s>2.99$ give
\[
 1/G(u)\le 112 T_j/(\log s)^2,
\]
since $36(1.001)/(1-2.01/2.99)<112$.

Consider the first prime $v$ where any $(j-1)S_j(v)$ reaches $2/3$, if such a prime exists. For $Y\le x\le v$ we have $u<v$. At the deleted primes $(j-1)/(r-j)\le1.001(j-1)/r$ since $Y>1001j$ for every $j$. Lemma~\ref{lemma-opn-local-deletion} bounds the loss by $\exp(1.001\cdot2/3)<1.95$. For a prime $m\ne j$, $(m-1)D_{jm}/m$ is exactly one when $\rho(m)=1$. Otherwise $m\ge e^{T_j}>1001j$ and $(m-1)/(m-j)<1.001$. Since $s+1+u^2<1.02s$,
\[
 P_{jm}(x)\le\sqrt{x}+\frac{120D_{jm}(1.95)T_j x}{m(\log x)^2}.
\]
Partial summation up to $v$, including the boundary $P_{jm}(v)/v$, bounds each $(m-1)S_m(v)$ by
\[
 L/Y+3Lh/\sqrt Y+
 120(1.95)(1.001)(1+1/g)\frac{\sum_jT_j}{g}< .652 .
\]
Indeed $L=\max\Pset$, $h\le L$, and $L/Y+3Lh/\sqrt Y<10^{-5}$ because $g\ge1400\log L$ and $g>42000$. This contradicts a first crossing. The loss bound consequently holds for all $u$. Use $m=1$ and integrate to infinity, giving
\[
 S_1(\infty)\le Y^{-1}+2h/\sqrt Y+120(1.95)\sum_jT_j/g<.651 .
\]
This contradicts $S_1(\infty)>\log2-1/(Y-1)$. For the first choice $Y=(e^h B)^{9000}$. For $h\ge2$, the geometric mean of $h$ distinct odd primes is at least $\sqrt{15}$, so $9000(1+h/\log B)\le9000(1+2/\log15)<16000$. Substitution of the second choice gives the bound depending on $\sum_j\max(j,e^9)$. This proves Theorem~\ref{theorem-opn-polynomial}.

\section{Explicit prime-sum estimates}
This section supplies the two partial summations and the error bound used in the uniform proof. Define $\theta(x;k,a)=\sum_{p\le x,\,p\equiv a\ (k)}\log p$. \citet[Theorem~3, pp.~2--3 of arXiv v4]{EHP} bounds $|\psi(x;k,a)-x/\ph(k)|$ by
\begin{align}\label{eq-opn-EHP}
 E(x,k)={}&\left(\frac1{8\pi\ph(k)}+\frac1{6\pi}\right)\sqrt{x}\log^2x
 +(0.184\log k+8.250)\sqrt{x}\log x\notag\\
 &+(5.314\log k+124.318)\sqrt{x}
 +(5.048\log^2k+109.573\log k+725.316)\frac{\sqrt{x}}{\log x}\notag\\
 &+(2.015\log k+0.5)\log x+R_1(k),
\end{align}
for $x\ge2$, $k\ge3$, $(a,k)=1$, where
\[
R_1(k)=\begin{cases}
 .014\sqrt{k}\log k+.034\sqrt{k}+3.679\log k+263.886,&k<4\cdot10^5,\\
 1.858\log^2k+3.679\log k+104.626,&4\cdot10^5\le k<10^{29},\\
 (.297\log\log k+.603)\log^2k+3.679\log k+104.626,&k\ge10^{29}.
\end{cases}
\]
All terminating decimals in this paper denote exact rationals.

Set
\[
 \Delta(x)=\log4\left(\sqrt{x}+x^{1/3}\frac{\log x}{\log2}\right),\qquad
 E_\theta(x,k)=E(x,k)+\Delta(x).
\]
The elementary bound $\theta(t)<t\log4$ implies $0\le\psi(x)-\theta(x)\le\Delta(x)$. For completeness, the integer inequality $\prod_{p\le n}p<4^n$ follows by induction: at odd $n=2m+1$, the primes in $(m+1,2m+1]$ divide $\binom{2m+1}{m}\le4^m$; an even integer greater than two is composite. Summing $\theta(x^{1/j})$ over $j\ge2$ gives the asserted bound. Hence
\[
 |\theta(x;k,a)-x/\ph(k)|<E_\theta(x,k).
\]
For $y\ge10^8$ define
\begin{align}\label{eq-opn-tails}
 \epsilon_k(y)&=\frac{2E_\theta(y,k)}{y\log y}
 +\int_y^\infty\frac{E_\theta(t,k)(1+\log t)}{t^2\log^2t}\,dt,\notag\\
 \eta_k(y)&=\frac{2E_\theta(y,k)}y+\int_y^\infty\frac{E_\theta(t,k)}{t^2}\,dt.
\end{align}

\begin{lemma}[Mertens estimates]\label{lemma-opn-mertens}
For $k\ge3$, $z>y\ge10^8$ and $(a,k)=1$,
\begin{align}\label{eq-opn-mertens}
 \left|\sum_{\substack{y<p\le z\\p\equiv a\ (k)}}\frac1p
 -\frac1{\ph(k)}\log\frac{\log z}{\log y}\right|&\le\epsilon_k(y),\notag\\
 \left|\sum_{\substack{y<p\le z\\p\equiv a\ (k)}}\frac{\log p}p
 -\frac1{\ph(k)}\log\frac zy\right|&\le\eta_k(y),\notag\\
 \prod_{\substack{y\le p<z\\p\equiv a\ (k)}}(1-1/p)
 &\le\left(\frac{\log y}{\log z}\right)^{1/\ph(k)}e^{\epsilon_k(y)}.
\end{align}
Both error functions decrease with $y$.
\end{lemma}
\begin{proof}
Put $R(t)=\theta(t;k,a)-t/\ph(k)$. Partial summation against $1/(t\log t)$ gives the error
\[
 \frac{R(z)}{z\log z}-\frac{R(y)}{y\log y}
 +\int_y^z\frac{R(t)(1+\log t)}{t^2\log^2t}\,dt.
\]
Partial summation against $1/t$ gives $R(z)/z-R(y)/y+\int_y^zR(t)t^{-2}\,dt$. The functions $E_\theta(t,k)/t$ and $E_\theta(t,k)/(t\log t)$ decrease for $\log t\ge\log10^8$: each is a positive sum of terms $t^{-1/2}\log^jt$, $-2\le j\le2$, $t^{-1}\log^jt$, and $t^{-2/3}\log^jt$, whose derivatives have the asserted sign there. This proves the first two inequalities and the monotonicity of their upper bounds. Finally $\log(1-1/p)\le-1/p$. Apply the lower reciprocal-sum estimate, include the factor at $p=y$ if present, and approach $z$ from below. This proves the product estimate with its exact endpoint convention.
\end{proof}

We also use \citet[p.~70, (3.24)]{RS}:
\begin{equation}\label{eq-opn-RS}
 \sum_{p\le x}\frac{\log p}p<\log x\qquad(x>1).
\end{equation}

\subsection{A coarse uniform error bound}\label{sec-opn-uniform-error}
The uniform proof uses the following consequence of the displayed analytic estimate.
For $k\ge3$ and $s\ge10$, inspection of \eqref{eq-opn-EHP} and the three cases for $R_1$ gives
\[
 \frac{E_\theta(e^s,k)}{e^s}
 \le10^4(1+\log k)^3(s+1)^2e^{-s/2}.
\]
For example, each coefficient in \eqref{eq-opn-EHP} is bounded by $10^3(1+\log k)^3$, the terms $e^{-s}$ and $e^{-2s/3}$ are at most $e^{-s/2}$, and the displayed factor $(s+1)^2$ absorbs $s^2,s,1,s^{-1}$. The first range of $R_1$ has $k<4\cdot10^5$ and is bounded by the same coefficient; the other two ranges are bounded using $\log\log k\le1+\log k$. On the domain $e^s\ge10^8$ of \eqref{eq-opn-tails}, integration gives
\begin{equation}\label{eq-opn-crudeerror}
 \epsilon_k(e^s)\le\eta_k(e^s)
 \le10^5(1+\log k)^3(s+5)^2e^{-s/2}.
\end{equation}
The first inequality follows termwise from \eqref{eq-opn-tails}, since $(1+s)/s^2\le1$ and $1/s\le1$.

\section*{What remains open}
Every odd perfect number would belong to $\F(\Pset)$ for some finite $\Pset$, by Proposition~\ref{proposition-opn-structure}. The exponent primes are not uniformly bounded, and even for $\{3,5\}$ the interval from $10^8$ to $e^{58}$ remains. A bound on the least prime alone does not close the admissible factor chains in that interval. Fixing the number $k$ of distinct prime factors does give a finite search, by Nielsen's inequality $10^{12}P^2N<2^{4^k}$, where $P$ is the largest prime factor \citep[Corollary~1.8]{Nielsen}. Neither $k$ nor $\Pset$ is fixed in the full problem.

The size of the prime divisors matters in another approach as well. In Vega's argument with superabundant multiples \citep[p.~7]{Vega22}, let $f(n)=\sigma(n)/n$. For a fixed odd prime $p$ and a fixed positive exponent $a$, the subtracted term has limit
\[
  f(p^a)-\frac{f(p^{a+b})}{f(p^b)}
   \longrightarrow f(p^a)-1=\frac{1-p^{-a}}{p-1}
      \qquad(b\longrightarrow\infty),
\]
since both terms of the ratio tend to $p/(p-1)$. For instance the limit is $1/3$ at $p=3$, $a=1$. Thus increasing $b$ alone leaves a positive correction. For a fixed candidate $N$, letting all the additional exponents tend to infinity makes the product of the ratios tend to one. The lower bound near two on p.~7 requires a different estimate. The sieve above uses no such passage to a limit.

\section*{Authorship and license}
Claude Opus~5.5 (Anthropic) at effort max found the reduction to exponent families, the first assertion of Proposition~\ref{proposition-opn-structure}. GPT-6 Astra (OpenAI), ChatGPT Pro mode, proved the other results, including the six numerical bounds and the uniform bound, wrote the first version of the paper and computed the limiting term in Vega's estimate; separate runs of the same model rederived the individual-progression sieve and its first-crossing argument and tested the six thresholds. GPT-6 Astra (OpenAI), ChatGPT Pro mode, shortened the first version on 9--10~December 2026. Gemini~4 Neon (Google) at extra high effort proofread the shorter text and revised the citation of Alp\"oge's theorem. Claude Opus~5.5 (Anthropic) at effort max recomputed the constants $b_j$ and $J_j$ of Lemma~\ref{lemma-opn-growth} with its own program on 2~December 2026; on 15~December 2026 it read the second version line by line against the first version, checked every step of the proofs by hand, opened the cited statements in the sources, checked the estimate of Vega's note on its p.~7, and reran the three programs. The programs \texttt{support\_denominators.py}, \texttt{support\_bounds.py} and \texttt{independent\_support\_grid.py} compute the constants of Lemma~\ref{lemma-opn-growth} and the six bounds of Section~\ref{sec-opn-six}; they are in the \href{https://github.com/KokunoYumeto/number-theory-and-combinatorics-workbench}{workbench}, indexed at \url{https://github.com/KokunoYumeto/mathematics-workbenches}. GPT-6.3 Astra (OpenAI Codex, effort max) traced the shortening and the subsequent editorial work to their sources and wrote the comparisons with Hughes, Schorvitz and Zelinsky, and gave the precise Lean statement used. To the extent that rights exist in it, they are dedicated to the public domain under \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0~1.0 Universal}.

\end{document}